\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,tikz,microtype}
\usepackage[margin=1.17in,headheight=14pt]{geometry}
\usepackage[colorlinks,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Reflection at the mean and sharp Cramer inequalities for log-concave densities},pdfauthor={Mingchang Liu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf1}

\DeclareMathOperator{\Cov}{Cov}

\title[Reflection at the mean and Cram\'er inequalities]{Reflection at the mean and sharp Cram\'er inequalities for log-concave densities}
\author{Mingchang Liu}
\date{}
\begin{document}
\begin{abstract}
The Hellinger affinity of a planar log-concave probability density with its reflection about its mean is at least \(4/e^2\). Equality characterizes affine images of products of one-sided exponential densities. The proof reduces the inequality to log-affine laws and varies the sides of a polygon. For every \(p>0\) we also give a sharp bound for the integral of \(e^{-pI}\) on the line, where \(I\) is the Cram\'er transform. A one-sided exponential attains equality. A convolution identity gives the order-two integral inequality in the plane.
\end{abstract}
\maketitle
\section{Reflection about the mean}
Let \(f\) be a log-concave probability density on \(\R^2\) with mean \(w\). How much of its mass can be matched to its reflection in \(w\)? Consider the Hellinger affinity
\[
     \mathcal{A}(f,w)=\int_{\R^2}\sqrt{f(w+x)f(w-x)}\,dx .
\]
A centrally symmetric density has affinity one. For the product exponential \(f(x_1,x_2)=e^{-x_1-x_2}\mathbf{1}_{\{x_1,x_2>0\}}\), the mean is \((1,1)\). The two supports intersect in the square \([0,2]^2\), where the geometric mean of the densities is \(e^{-2}\) (Figure~\ref{fig:wedge}).
\begin{theorem}\label{thm:affinity}
Let \(f\) be a full-dimensional log-concave probability density in the plane, with mean \(w=\int x f(x)\,dx\). Then
\[
                         \mathcal{A}(f,w)=\int_{\R^2}\sqrt{f(w+x)f(w-x)}\,dx\ge 4/e^2 .
\]
Equality holds precisely for images of the product exponential under invertible affine maps, up to equality almost everywhere.
\end{theorem}
\begin{figure}[tb]
\centering
\begin{tikzpicture}[scale=.92,font=\small]
\fill[blue!8] (0,0) rectangle (3.1,3.1);
\fill[orange!12] (-1.1,-1.1) rectangle (2,2);
\fill[green!20] (0,0) rectangle (2,2);
\draw[blue!65!black,thick,->] (0,0)--(3.1,0);
\draw[blue!65!black,thick,->] (0,0)--(0,3.1);
\draw[orange!60!black,thick,dashed,->] (2,2)--(-1.1,2);
\draw[orange!60!black,thick,dashed,->] (2,2)--(2,-1.1);
\fill (1,1) circle (1.7pt) node[above right] {\(w\)};
\node[below left] at (0,0) {\((0,0)\)};
\node[above right] at (2,2) {\((2,2)\)};
\node[blue!65!black,below left] at (3.1,3.1) {\(S\)};
\node[orange!60!black] at (1.00,-.55) {\(2w-S\)};
\end{tikzpicture}
\caption{The solid rays bound the support \(S\) of the product exponential. The dashed rays bound its reflection about \(w=(1,1)\). On their common square the geometric mean of the two densities is \(e^{-2}\).}
\label{fig:wedge}
\end{figure}
For the uniform density on a convex body \(K\) the affinity is \(|K\cap(2w-K)|/|K|\). Milman and Pajor \cite{MP} give the lower bound \(2^{-d}\) for this ratio in dimension \(d\). Optimizing such overlaps over translations leads to the Kovner--Besicovitch measure of symmetry. For finitely many convex bodies Feldman \cite{Feldman} compares the overlap after centroid alignment to the maximum over translations. For two planar bodies the sharp fraction is \(4/9\). Alonso-Guti\'errez \cite[Theorem~1.1]{RS} proves a reverse Rogers--Shephard inequality for two log-concave functions with opposite barycenters and a common maximum point at zero. In Theorem~\ref{thm:affinity} the reflection is about the mean, which differs from the mode in the equality case. Affine products of one-sided exponentials also give equality in the sharp entropy bound for log-concave densities at prescribed covariance \cite{entropy}.

For a nonzero integrable log-concave function \(g\) on \(\R^d\) set
\begin{equation}\label{eq:Hg}
   H_g(x)=\inf_{\lambda\in\R^d}\log\int_{\R^d}g(y)e^{\lambda\cdot(y-x)}\,dy .
\end{equation}
For a probability density this is the negative of its Cram\'er transform. For general \(g\) one adds \(\log\int g\) to the negative transform of its normalized density. The next two theorems compare Lebesgue integrals on the space of means \(x\). For estimates involving depth and integration under the law of the sampled point, see \cite{BC,GT}.
\begin{theorem}\label{thm:pressure}
Let \(k>1\) and let \(g\) be a nonzero integrable log-concave density on \(\R\), of arbitrary positive mass. Then
\[
 \int_{\R}e^{(k-1)H_g(x)}\,dx
 \le \frac{e^{k-1}\Gamma(k)}{k^k}\left(\int_{\R}g^{1-1/k}\right)^k .
\]
Equality holds exactly for one-sided exponentials up to a positive multiple and an invertible affine change of variable.
\end{theorem}
\begin{theorem}\label{thm:planar-cramer}
For a log-concave Lebesgue density \(g\) of positive finite mass on \(\R^2\),
\[
   \int_{\R^2}e^{H_g(x)}\,dx\le \frac{e^2}{16}
          \left(\int_{\R^2}\sqrt{g(y)}\,dy\right)^2 .
\] Its equality cases are precisely the affine exponential products, up to normalization.
\end{theorem}
For the scalar exponential the minimizing tilt on \(x>0\) is \(1-1/x\), giving \(H_g(x)=1+\log x-x\). Gamma integration yields the stated constant. The planar assertion instead follows by applying Theorem~\ref{thm:affinity} to a tilt with prescribed mean. We give the link first. The planar proof uses variations of the supporting lines. For general \(k\) on the line, we vary the slopes of the log density and show that an extremizer has no interior change of slope.

\subsection{A convolution at the midpoint}
In dimension \(d\), define \(\mathcal A\) by the same integral over \(\R^d\).
\begin{proposition}[Midpoint identity]\label{prop:midpoint}
Let \(g\) be an integrable log-concave function of positive mass on \(\R^d\). Put \(B=\int\sqrt g\) and let \(M\) be the midpoint of two independent samples from \(\sqrt g/B\). With \(f_x\) the probability tilt of \(g\) of mean \(x\),
\begin{equation}\label{eq:midpoint}
 \int_{\R^d}e^{H_g(x)}\,dx=\frac{B^2}{2^d}\,\E\frac1{\mathcal A(f_M,M)} .
\end{equation}
\end{proposition}
\begin{proof}
At an interior point \(x\) of the support there is a unique tilt
\[
 f_x(y)=g(y)\exp\{\lambda(x)\cdot(y-x)-H_g(x)\}
\]
of mean \(x\). Indeed, a small ball about \(x\) in the support gives coercivity of the log integral in \(\lambda\). Fatou's lemma gives lower semicontinuity. An integrable log-concave tilt has exponential tails, so the minimizing parameter is interior to the domain of finiteness. Strict convexity and differentiation give uniqueness and the mean equation. Off the closed support \(e^{H_g}\) vanishes by separation. Multiplication cancels the two linear exponents and gives
\[
 (\sqrt g *\sqrt g)(2x)=e^{H_g(x)}\mathcal{A}(f_x,x).
\]
Multiplying by the reciprocal affinity and integrating the midpoint density \(2^d B^{-2}(\sqrt g *\sqrt g)(2x)\) gives \eqref{eq:midpoint}.
\end{proof}
In dimension two Theorem~\ref{thm:affinity} now gives Theorem~\ref{thm:planar-cramer}. Equality requires almost every midpoint tilt to have equality in Theorem~\ref{thm:affinity}. Undoing any one such tilt leaves a log-affine density on a wedge. Integrability forces positive decay along both rays, so an invertible affine change gives the claimed exponential product. The converse follows by separation of variables.

\section{Centered reflection in the plane}\label{sec:planar}

For a probability law \(\mu\) of mean zero, write \(\check\mu\) for
its image under \(x\mapsto-x\), and put
\[
 \mathcal A(\mu)=\int\sqrt{\frac{d\mu}{d\rho}
                            \frac{d\check\mu}{d\rho}}\,d\rho,
 \qquad \rho=\mu+\check\mu.
\]
The value is independent of the dominating measure. It is invariant
under invertible linear maps and, after centering, under invertible
affine changes of the original variable. On a cone generated by two
independent rays, the product of two one-sided exponentials gives
\(4/e^2\). To prove that this is the only law of equality in the plane,
we first pass to densities with affine logarithm. Their affinity is
the ordinary area of a central intersection divided by a tilted area.
This allows the sides of the support and the center to be varied
separately. The last part of the proof explains why equality survives
these reductions only for the exponential cone itself.

\subsection{Reduction to densities with affine logarithm}
A log-affine law will mean one with density proportional to
\(e^{-h\cdot x}\) on a closed convex set, with respect to Lebesgue
measure in its affine hull. The value of the density on the relative
boundary is immaterial. A point mass is included. We use the measure
characterization of log-concavity, in which the measure of a Minkowski
interpolant of two compact sets is at least the geometric interpolant
of their measures. Such a measure has a log-concave density on its
affine hull, and the class is closed under weak convergence
\cite{Borell,SW}. For the closure, apply the set inequality first to open
neighborhoods of the two compact sets, bound the interpolant by a
closed neighborhood of their interpolant, and decrease the radii to
zero. A full-dimensional integrable log-concave density can be taken
bounded. Indeed, on an interior ball it is bounded below by a positive
constant. Interpolating that ball halfway to a point of arbitrarily
large density would produce a ball of fixed volume with arbitrarily
large mass. Its tails have finite second moments: the survival
functions of the two signs of each coordinate are log-concave by
marginalization \cite{Prekopa}, and a nonconstant decreasing log-concave survival
function is exponentially bounded at infinity.

Constrained localization for log-concave measures was developed by
Fradelizi and Guédon \cite{FG04,FG06}. Here we need a mixture whose
components all retain the prescribed mean. We give the argument in
finite dimension and apply it in dimensions one and two.

\begin{lemma}[Mixtures at a prescribed mean]\label{lem:pl-mixture}
Let \(j\ge1\) be an integer. Every centered log-concave probability
law on \(\R^j\) is a probability mixture of centered log-affine laws
of dimension \(j\) and centered log-concave laws supported on proper
linear subspaces of \(\R^j\).
\end{lemma}
\begin{proof}
First work in a fixed compact convex window \(K\) containing zero.
The class of centered log-concave laws on \(K\) is weakly compact.
Choose a dense sequence \((u_i)\) in the unit ball of \(C(K)\).
For a continuous test \(\psi\) and \(\delta>0\), maximize
\[
 J(\mu)=\int\psi\,d\mu+
       \delta\sum_{i\ge1}2^{-i}\left(\int u_i\,d\mu\right)^2 .
\]
The series is uniformly convergent. Use coordinates on the affine
hull of a maximizing law, with zero as origin. A zero-dimensional
maximizer already has the required form. Otherwise its covariance is
invertible and its density on the relative interior of its support
has the form \(f=e^{-V}\), with \(V\) convex and bounded below.
Also \(V\in L^2(f)\), by bounded support and the bound on \(v^2e^{-v}\)
for \(v\) bounded below. Let \(\ell\) be the orthogonal projection
of \(V\) on the affine functions in \(L^2(f)\). Then \(b=V-\ell\) is
convex, bounded below and orthogonal to the constant and coordinate
functions on this hull.

Consider the probability densities proportional to
\(f(x)\exp(sb(x)+v(s)\cdot x)\). Their covariance at \(s=0,v=0\)
is invertible, so the implicit function theorem gives \(v(0)=0\)
and a differentiable \(v(s)\) for which the mean remains zero for
both signs of \(s\) near zero. Differentiation under the integral
is justified by bounded support, boundedness of \(\ell\), and
boundedness of \((1+|V|)^2e^{-(1-s)V}\) for \(s\) near zero.
Orthogonality gives \(v'(0)=0\); the derivative of the normalized
density is \(bf\) in \(L^1\). These laws are log-concave since the
coefficient of \(V\) in their logarithm is \(-(1-s)\). The derivative
of \(J\) in direction \(bf\) is therefore zero.

The density \(f(1+sb)\) also has mass one and mean zero. For small
\(s>0\) the factor is positive, and \(t\mapsto-t+\log(1+st)\) is
decreasing and concave on the range of \(b\). Thus the logarithm of
the new density, \(-\ell-b+\log(1+sb)\), is concave. Along this
linear perturbation the increase in \(J\) is exactly
\[
 \delta s^2\sum_{i\ge1}2^{-i}\left(\int u_i b f\right)^2 .
\]
Maximality and density of the tests give \(b=0\) almost everywhere.
Every such maximizer is log-affine on its relative support. Letting
\(\delta\) decrease to zero shows that every continuous linear test
has the same supremum on the centered log-affine laws in \(K\) as on
the centered log-concave laws in \(K\). Separation puts the latter
in the weak closed convex hull of the former.

For an arbitrary law, truncate on expanding balls and recenter each
truncation at its own mean. The laws and their second moments
converge. Approximate each by a finite mixture from the preceding
paragraph, within its own compact window. We may ask that the
mixtures converge weakly to the original law and that their second
moments remain bounded, say by \(C\), since the second moment is a
continuous test on each window. Regard the mixing measures as
probabilities on the space of probability laws with the weak topology.
The laws of second moment at most \(R\) form a weakly compact set,
by tightness and lower semicontinuity. Its complement has mixing
probability at most \(C/R\). Thus the mixing measures have a weak
limit along a subsequence. Testing against bounded continuous
functions shows that its barycenter is the required original law.

We record why a full-dimensional component cannot acquire a curved
logarithm in this limit. For any \(R\), the weak closure of the
centered log-affine laws of second moment at most \(R\) has limiting
mixing probability at least \(1-C/R\). Its members are centered by
uniform first-moment integrability and log-concave by weak closure.
If a limit has dimension less than \(j\), its affine hull contains
its mean zero, so the limit belongs to the second class in the lemma.
For a limit of dimension \(j\), we must also recover its affine
logarithm. Lower-dimensional supports along an infinite subsequence
would, by compactness of the possible linear subspaces, put the
limit on a proper subspace. The supports are therefore eventually
full-dimensional. The limit contains zero in the interior of the
convex hull of its support, since it is centered and nondegenerate.
Choose finitely many small balls of positive limiting mass such that
selecting one point in each still gives a convex hull containing
a fixed ball \(B(0,r)\). This is possible by first choosing a finite
set of support points with zero in the interior of their convex hull,
then decreasing the radii. Each ball eventually contains a point
where the approximating density exceeds a common \(c>0\), by its
mass and volume. Log-concavity gives the same lower bound throughout
\(B(0,r)\). For log-affine densities \(e^{-h_i\cdot x}/Z_i\), mass
one now bounds \(1/Z_i\) above by integrating over the half-ball
\(h_i\cdot x\le0\); the lower bound at \(r h_i/|h_i|\) also bounds
\(|h_i|\). Thus the affine logarithms converge along a subsequence.

For the closed supports \(P_i\supset B(0,r)\) the gauges
\(\inf\{s>0:x\in sP_i\}\) are nonnegative, homogeneous and
\(1/r\)-Lipschitz by subadditivity. They converge along a further
subsequence uniformly on the unit sphere. The closed unit sublevel
of the limit gauge has interior, and membership in \(P_i\) converges
away from its boundary, a Lebesgue null set. Local convergence of the
affine densities and weak convergence therefore identify the
limiting law as log-affine. Taking the union of these weak closures
as \(R\) tends to infinity proves the assertion.
\end{proof}

For any two probability laws \(\mu,\nu\), their affinity is
\begin{equation}\label{eq:pl-dual}
 \inf_u \frac12\left(\int u\,d\mu+\int u^{-1}\,d\nu\right),
\end{equation}
where \(u\) and \(1/u\) are positive, bounded and continuous.
The inequality between arithmetic and geometric means proves one direction.
For the other, take densities relative to \(\mu+\nu\), use their
square-root ratio truncated to \([1/k,k]\), and approximate that
bounded test by continuous functions with the same bounds in
\(L^1(\mu+\nu)\). Inverting the approximants preserves convergence
for fixed \(k\). The pointwise minimized integrands decrease to the
geometric mean as \(k\) increases. For each admissible \(u\) the two
bounded continuous tests \(u\) and \(u^{-1}\) make the expression
in~\eqref{eq:pl-dual} continuous under joint weak convergence of the
two laws. Its infimum is therefore upper semicontinuous. The same
expression is linear in the pair of laws. Taking the infimum
after averaging shows that the affinity of a mixture and its
reflection is at least the average component affinity, even when
some components are singular.

\begin{corollary}[Reflection on a line]\label{cor:pl-line}
Every centered log-concave probability law on \(\R\) has affinity at
least \(2/e\). Equality holds precisely for centered one-sided
exponentials, in either orientation and at any positive scale.
\end{corollary}
\begin{proof}
On a line, a centered log-affine density with nonzero slope is, up to a change
of scale and reflection, the recentering of \(e^{-x}/(1-e^{-L})\)
on \([0,L]\), or its limit at \(L=\infty\). For finite \(L>0\)
the mean \(1-a\), \(a=L/(e^L-1)\), is at most \(L/2\). Its centered
affinity is therefore
\[
 \frac{2(1-a)e^{a-1}}{1-e^{-L}}>\frac2e.
\]
Indeed \((1-a)e^a\ge1-a^2\) and \(a^2<e^{-L}\) because
\(2\sinh(L/2)>L\). A uniform interval has affinity one, and a
one-sided exponential has affinity \(2/e\). The point mass at zero
has affinity one. Lemma~\ref{lem:pl-mixture} for \(j=1\) and
\eqref{eq:pl-dual} now give the lower bound for every centered
log-concave law on the line.

At equality, almost every mixture component must itself attain
\(2/e\), and hence has density
\(f_b(x)=|b|e^{bx-1}\ind_{\{bx\le1\}}\) for some \(b\ne0\).
Equality also holds in the pointwise Cauchy--Schwarz inequality
for the two random functions \(\sqrt{f_b(x)}\) and
\(\sqrt{f_b(-x)}\) of the mixing variable, for almost every \(x\).
Consequently, for almost every independently sampled pair \(b,c\),
\(f_b(x)f_c(-x)=f_c(x)f_b(-x)\) for almost every \(x\).
On a common interval about zero both component ratios are positive,
so \(e^{2bx}=e^{2cx}\) there almost everywhere. Thus \(b=c\)
almost surely and the mixture is a single centered exponential.
\end{proof}

In particular every centered
component supported on a proper subspace of the plane has affinity
strictly greater than \(4/e^2\).

\subsection{Varying the sides and the center}
Let \(P\) be a closed full-dimensional convex set in the plane with
an integrable exponential tilt. For \(w\in\operatorname{int}P\) set
\begin{equation}\label{eq:pl-gd}
 G_P(w)=\min_h\int_Pe^{-h\cdot(x-w)}\,dx,\qquad
 D_P(w)=|P\cap(2w-P)|,\qquad F(P,w)=\log\frac{G_P(w)}{D_P(w)}.
\end{equation}
The recession cone of \(P\) consists of vectors \(v\) such that
\(P+t v\subset P\) for all \(t\ge0\). A rate \(h\) gives a finite
integral exactly when \(h\cdot v>0\) on every nonzero recession
direction. Necessity follows by translating a fixed interior ball
along such a ray, taking disjoint translates. For sufficiency,
if \(x_i\in P\) escapes to infinity and \(x_i/|x_i|\to v\), then
convex combinations of any fixed \(y\in P\) with \(x_i\) show that
\(y+t v\in P\) for all \(t>0\). Compactness of the unit recession
directions therefore gives \(h\cdot x\ge c|x|\) on the tail for
some \(c>0\), also for all rates near \(h\). For bounded \(P\) the
tail condition is empty. In particular the finite domain is open.
It is nonempty for any polyhedron with a pointed recession cone.

A ball about \(w\) in \(P\) makes the integral coercive in \(h\)
by integration on a smaller ball opposite \(h\). Fatou's lemma
and strict convexity give the unique minimizer. Differentiating
there shows that its normalized law has mean \(w\). The overlap
is bounded, since opposite unbounded overlap directions would put
a line in the recession cone. At the minimizing rate, reflection
cancels the exponent, so the centered affinity is \(D_P(w)/G_P(w)\).
Both areas transform by the same determinant under affine maps.

\begin{proposition}[Polygonal supports]\label{prop:pl-polygon}
Fix an integer \(N\ge3\). Let \(P\) range over intersections of at
most \(N\) closed halfplanes with nonempty interior and pointed
recession cone, including unbounded polygons, and let
\(w\in\operatorname{int}P\). The maximum of \(F(P,w)\)
is \(F_0=\log(e^2/4)\). At a maximizing pair the support is a
translated wedge, and the minimizing tilt in~\eqref{eq:pl-gd} gives
a product of two one-sided exponentials in coordinates along its rays.
\end{proposition}

We first find a maximizing polygon. The exponential orthant gives
\(F_0\), so the supremum is at least this large. Translate each marked polygon in a maximizing sequence
so that \(w=0\), then normalize the covariance of its tilted law to
the identity. The resulting laws are tight and their second moments
uniformly integrable. In fact for either sign of a coordinate \(Y\)
the survival function \(p(t)=\Pr\{Y\ge t\}\) is log-concave,
\(p(2)\le1/4\) and \(p(-2)\ge3/4\) by Chebyshev. Concavity of
\(\log p\) gives \(p(2+t)\le e^{-t\log(3)/4}/4\) for \(t\ge0\),
with the same conclusion if \(p(2)=0\). Applying this to the two
coordinate axes gives a common exponential tail. A subsequential
limit still has mean zero and covariance the identity. As in the
proof of Lemma~\ref{lem:pl-mixture}, the densities are bounded below
on a common ball \(B(0,r)\) and their affine logarithms have bounded
coefficients there. Their overlaps lie in a fixed ball: if \(x,-x\)
belong to a support, the density at one of these two points is at
least its value at zero, using the closed-support representative.
The halfway interpolant of that point and \(B(0,r)\) has density
bounded below, hence cannot escape to infinity by tightness.

Pass to limits of the rates, normalizers, outward unit normals and
offsets in \([r,\infty]\), repeating a side if necessary to keep the
list length fixed. An inequality with offset tending to infinity
disappears. Membership converges strictly inside and strictly
outside the limiting polyhedron. The limiting density is log-affine,
with mass one and mean zero. The bounded overlaps converge in area,
also by convergence away from their null boundaries. Their areas
are bounded below by \(|B(0,r)|\); in particular the limiting
objective is finite. We have obtained a maximizing polygon \(P\)
with minimizing rate \(h\), mark zero, and
\begin{equation}\label{eq:pl-compet}
 Z=G_P(0),\qquad D=D_P(0)\le 4Z/e^2,\qquad \Cov X=I .
\end{equation}

The first variation of each supporting line determines both the
length and the midpoint of the part of its side in the overlap.

\begin{lemma}[Stationary sides]\label{lem:pl-edge}
Let \((P,0)\) maximize \(F\) under the facet bound of
Proposition~\ref{prop:pl-polygon}, and let \(h,Z,D\) be as in
\eqref{eq:pl-compet}. Each irredundant side \(E\) meets \(-P\)
in a segment \(I_E\) of positive length \(d_E\). With \(d\ell\)
denoting arclength,
\begin{equation}\label{eq:pl-edge}
 Z_E=\int_Ee^{-h\cdot x}\,d\ell(x)=\frac{2Z}{D}d_E,\qquad
 \frac1{Z_E}\int_E x e^{-h\cdot x}\,d\ell(x)
                 =\operatorname{mid}(I_E).
\end{equation}
The boundaries \(\partial P\) and \(\partial(-P)\) meet only in
transverse crossings in the relative interiors of two sides.
\end{lemma}
\begin{proof}
Vary the supporting line of one side outward at unit speed. The first variation
of \(G_P(0)\) is \(\int_E e^{-h\cdot x}\,d\ell>0\).
If \(I_E=E\cap(-P)\) had zero length, the right variation of \(D\)
would vanish. If the line of \(E\) coincided with a supporting line
of \(-P\) on a segment, the unchanged constraint of \(-P\) on
that line would still bound the overlap. The opposite unchanged
constraint of \(P\) would do the same for the reflected movement.
Here both halfplanes have the same inward side since zero is interior.
Either possibility contradicts maximality. Thus \(d_E=|I_E|_1>0\)
and there are no coincident active supporting lines.

Small tilts and shifts of the supporting line allow an arbitrary
affine normal speed \(a(x)\) on \(E\), of either sign. The variations
of \(G_P(0)\) and \(D\) are, respectively,
\[
 \int_E a(x)e^{-h\cdot x}\,d\ell(x),\qquad 2\int_{I_E} a(x)\,d\ell(x).
\]
Figure~\ref{fig:pl-side} shows the two segments contributing to the second integral.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=1.20,font=\small,line join=round]
 \def\poly{(-.35,1.95)--(-2.3,-.9)--(-.55,-1.25)--(.75,-1.15)--(2.3,.35)--cycle}
 \begin{scope}
   \clip \poly;
   \begin{scope}[rotate=180]\fill[blue!10] \poly;\end{scope}
 \end{scope}
 \foreach \sgn/\ink in {1/blue!45,-1/orange!55}{
   \begin{scope}[scale=\sgn]
     \fill[gray!20] (-.35,1.95)--(-.4925,2.0475)--(-2.4425,-.8025)--(-2.3,-.9)--cycle;
     \fill[\ink] (-1.186181,.727889)--(-1.328681,.825389)
                    --(-2.176196,-.413287)--(-2.033696,-.510787)--cycle;
   \end{scope}
 }
 \draw[blue!65!black,thick] \poly;
 \begin{scope}[rotate=180]\draw[orange!65!black,thick,dashed] \poly;\end{scope}
 \foreach \sgn/\ink in {1/blue!65!black,-1/orange!65!black}{
   \begin{scope}[scale=\sgn]
     \draw[\ink,line width=1.25pt] (-1.186181,.727889)--(-2.033696,-.510787);
   \end{scope}
 }
 \filldraw[fill=white,draw=blue!65!black] (-1.60994,.10855) circle (1.8pt);
 \fill (0,0) circle (1.4pt) node[below] {\(0\)};
 \node[blue!65!black] at (-1.03,1.62) {\(E\)};
 \node[blue!65!black] at (-2.05,.35) {\(I_E\)};
 \node[orange!65!black] at (2.17,-.37) {\(-I_E\)};
 \node[blue!65!black] at (-.26,1.54) {\(P\)};
 \node[orange!65!black] at (.25,-1.55) {\(-P\)};
\end{tikzpicture}
\caption{A polygon \(P\) and its reflection about \(0\). Moving the
line of \(E\) outward also moves its reflected line. To first order
the overlap gains a strip along \(I_E=E\cap(-P)\) and a second along
\(-I_E\). The open circle marks the midpoint of \(I_E\).}
\label{fig:pl-side}
\end{figure}

Here and below endpoints do not contribute. For the first formula,
use tangent-normal coordinates on the fixed supporting line. At
signed displacement \(t\) its swept strip has width bounded by
\(C|t|(1+|x|)\). On the line, away from endpoints, the signed
width divided by \(t\) tends to \(a(x)\) on the side and to zero
off it after restricting by the fixed inequalities. The old rate,
and rates near it, give a common integrable exponential bound
on all these strips restricted by the other inequalities: a limiting
direction of escaping points satisfies the original homogeneous
inequalities, and hence is a recession direction. A fixed ball
about the mark still gives coercivity. The perturbed minimizing
rates converge to the original one by testing the old rate and
applying Fatou and uniqueness to any limiting rate. The fixed-rate
difference quotients at the old and new minimizers bound the
difference quotient of the minimized integrals on either side.
This proves the formula by dominated convergence. For \(D\) the
overlaps stay uniformly bounded by the recession criterion; the
strips on the moving line and on its reflection are disjoint
there for small displacements. Fubini gives the stated derivative,
and also the zero right derivative previously used in the
zero-length case.

At a maximizing polygon the first variation of \(F\) vanishes.
Taking \(a\) equal first to one, then to a linear coordinate along
\(E\), gives the two identities in~\eqref{eq:pl-edge}.
The reflected sides have the corresponding activity. No vertex of
\(P\) can be on the boundary of \(-P\). Indeed at such a vertex
both incident sides would have segments in the overlap, by convexity
and activity. Hence the tangent cone of \(P\) there is contained
in that of \(-P\). If both bodies have a vertex, reversing their
roles gives equal tangent cones and coincident supporting lines on
a segment. If the reflected body has just one edge there, its
line supports \(P\), and its own activity again forces coincidence
on a segment. All intersections of the two boundaries are therefore
transverse crossings in the relative interiors of edges.
\end{proof}

Suppose a vertex \(v\) of \(P\) is in the interior of \(-P\).
Each incident overlap segment starts at \(v\). Measure arclength
from \(v\). By~\eqref{eq:pl-edge} the tilted mean on an incident
side is \(d_E/2\), at most half its length. Thus on a finite edge
the exponential weight is nonincreasing, strictly decreasing if the
edge is clipped. On an infinite side it decreases by integrability.
A density on the positive half-line bounded above by \(M\) and with
total mass \(z\) has mean at least \(z/(2M)\): the initial interval
of length \(z/M\) filled at height \(M\) minimizes the first moment,
strictly unless the two densities agree almost everywhere. Hence
\begin{equation}\label{eq:pl-vertex}
          e^{-h\cdot v}\ge \frac{Z_E}{d_E}=\frac{2Z}D\ge e^2/2 .
\end{equation}
The first inequality is strict on a clipped edge. On a full edge
its mean is the midpoint, so its exponential weight is constant
and the first inequality is an equality. A full and a clipped edge
cannot therefore meet at such a vertex.

\subsection{Counting crossings and estimating the marked overlap}
For a unit direction \(u\), the reciprocal of the radial length of
\(P\) is its gauge \(\gamma(u)\); an infinite length has reciprocal
zero. The continuous function \(\gamma(u)-\gamma(-u)\) changes
sign at each crossing and nowhere else. The two gauges cannot
vanish together because the recession cone is pointed. Consequently
there are \(2m\) crossings, where \(m\) is odd: on any half-turn
starting away from a zero the values at its endpoints have opposite
signs. Each of the \(m\) arcs on which \(P\) extends beyond \(-P\)
has exactly one exterior vertex, counting its directions to infinity
as a single vertex when \(P\) is unbounded. On a bounded such arc,
the crossings cannot be joined on the same edge while the intervening
segment is outside the convex set \(-P\). Two exterior vertices
would enclose an entire inactive edge. In the unbounded case the
recession directions form one connected interval, possibly a single
direction, lying in one exterior arc. A further finite exterior
vertex on that arc would force an inactive intervening edge or ray.
This gives the asserted count, including parallel infinite sides.
Figure~\ref{fig:pl-crossings} shows the configuration with three
exterior vertices and three antipodal pairs of crossings.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=0.8,line join=round,font=\small]
 \fill[blue!11] (2/3,1)--(-2/3,1)--(-4/3,0)--(-2/3,-1)
              --(2/3,-1)--(4/3,0)--cycle;
 \draw[blue!55!black,thick] (-2,-1)--(2,-1)--(0,2)--cycle;
 \draw[orange!65!black,thick,dashed] (2,1)--(-2,1)--(0,-2)--cycle;
 \fill (0,0) circle (1.5pt) node[below right] {$0$};
 \foreach \x/\y in {0.66667/1,-0.66667/1,-1.33333/0,-0.66667/-1,
                        0.66667/-1,1.33333/0}
    \fill (\x,\y) circle (1.6pt);
 \begin{scope}[shift={(2/3,1)}]
   \draw[thin,dotted] (0,0)--(123.69:.62);
   \draw[thin] (123.69:.35) arc[start angle=123.69,end angle=180,radius=.35];
   \node[font=\scriptsize] at (152:.51) {$\theta$};
 \end{scope}
 \node[blue!55!black] at (-.07,1.62) {$P$};
 \node[orange!65!black] at (0,-1.42) {$-P$};
\end{tikzpicture}
\caption{A centered triangle and its reflection have three antipodal
pairs of transverse crossings. The shaded hexagon is their common
part. The angle \(\theta\) is one of the six exterior turns in the second
variation of the overlap area.}
\label{fig:pl-crossings}
\end{figure}

Now move the mark \(w\) with \(P\) fixed. For the minimizing \(h(w)\),
differentiating its mean gives \(dw=-\Sigma\,dh\), with \(\Sigma\)
the covariance of the minimizing law. Thus
\(\nabla_w\log G_P=h(w)\) and
\(\nabla_w^2\log G_P=-\Sigma^{-1}\). The transverse crossings from
Lemma~\ref{lem:pl-edge} persist for nearby marks. The convolution
calculation leading to~\eqref{eq:pl-angles} below gives ordinary
second derivatives of \(D_P\) there. At the normalized maximum
\(\nabla\log D_P=h\), and taking the trace of the Hessian inequality
for \(F\) gives
\begin{equation}\label{eq:pl-mark}
       -\Delta D_P(0)\le(2-|h|^2)D .
\end{equation}
There is also a geometric expression for this Laplacian. Let
\(\theta\in(0,\pi)\) be the exterior turn of the overlap at a
crossing. Since \(D_P(w)=(\mathbf1_P*\mathbf1_P)(2w)\), transfer
one distributional derivative to each factor. The derivative of
each indicator is minus the outward normal times arclength measure.
At a transverse pair, the convolution of the two line measures
has density \(1/\sin\theta\) by the linear change of variables
from the two line parameters to their sum. The original two normals
have dot product \(-\cos\theta\), since the normal of the second
edge is reversed in the overlap. The chain rule supplies a factor
four. For nearby marks all crossings remain within the same
edge interiors and other pairs cannot meet, by transversality and
uniform boundedness of the intersections. One may first truncate
far outside this common ball, since cutoff sides contribute no
intersection there. Hence these distributional derivatives are
ordinary derivatives near zero and
\begin{equation}\label{eq:pl-angles}
 -\Delta D_P(0)=4\sum_{\text{crossings}}\cot\theta,\qquad
 \sum_{\text{crossings}}\cot\theta\ge2m\cot(\pi/m)\quad(m\ge3).
\end{equation}
For the inequality, the angles come in antipodal pairs, and the sum
of one representative from each pair is at most \(\pi\) by the
total turning of the overlap. For positive \(a,b\) with \(a+b\le\pi\),
\(\cot a+\cot b=\sin(a+b)/(\sin a\sin b)\) cannot increase when
the two angles are replaced by their mean. Repeatedly averaging
largest and smallest gives the bound, including when a turn is obtuse.

Two estimates for the minimizing tilt will also be used in passing
to general supports. For a log-affine law with mean zero and
covariance the identity in the plane they are
\begin{equation}\label{eq:pl-size}
 Z\le\sqrt{24\pi e},\qquad
 \sup_{x\in P}(-h\cdot x)\le\sqrt8\,|h|.
\end{equation}
For the first, the differential entropy of the law is \(\log Z\).
Project onto the unit direction of \(h\), using any direction when
\(h=0\). The marginal entropy is at most \(\frac12\log(2\pi e)\)
by the Gaussian entropy bound at variance one. The perpendicular
conditional law is uniform on an interval, with entropy one half
the logarithm of twelve times its conditional variance. The average
conditional variance is at most one by total variance. Jensen and
the entropy chain rule give the result. These entropies are finite:
the marginal is a bounded log-concave density with exponential tails,
and the uniform conditional entropy is the difference of the joint
and marginal entropies by integration of the conditional logarithm.

For the other estimate assume \(h\ne0\) and put
\(A=\sup_{P}(-h\cdot x)\), which is finite by tail positivity of the
rate. The density of \(-h\cdot X\) at \(t\) is proportional to
\(e^t L(t)\), with \(L(t)\) the perpendicular slice length, concave
on the interior of its support by convexity. The nonnegative
function \(L(t)/(A-t)\) is nondecreasing there, by interpolation
with points tending to the right endpoint. Thus \(S=A+h\cdot X\)
has a density \(s b(s)\) on \(s>0\), where \(b\) is nonincreasing
and extended by zero past any finite endpoint. Slicing the subgraph
of \(b\) horizontally expresses this law as a probability mixture
of scaled copies of the density \(2s\,\mathbf1_{(0,1)}(s)\).
The latter has first and second moments \(2/3,1/2\); mixing over
scales gives \(\mathbb E S^2\ge(9/8)(\mathbb E S)^2\) by
Cauchy--Schwarz. Since \(\mathbb E S=A\) and
\(\operatorname{Var} S=|h|^2\), this proves~\eqref{eq:pl-size}.

For \(m\ge3\), equations~\eqref{eq:pl-compet},
\eqref{eq:pl-mark}--\eqref{eq:pl-size} give
\begin{equation}\label{eq:pl-numerical}
 8\sqrt3\le 8m\cot(\pi/m)\le(2-|h|^2)D
        \le(2-|h|^2)\frac4{e^2}\sqrt{24\pi e}.
\end{equation}
The right side is at most \(8\sqrt{24\pi e}/e^2<16\).
For \(m\ge5\) the left side \(8m\cot(\pi/m)\) exceeds \(40\).
Since \(m\) is odd, only \(m=3\) remains in this range, and
\(8m\cot(\pi/m)=8\sqrt3\) gives
\[
 |h|^2\le 2-\sqrt{e^3/(2\pi)},\qquad \sqrt8\,|h|<2-\log2.
\]
For the strict numerical step one can use \(e>2.718\), \(\pi<22/7\)
and \(\log2<0.694\): squaring reduces the check to
\(2.718^3/(44/7)>(2-(2-0.694)^2/8)^2\).
It follows from~\eqref{eq:pl-vertex} and~\eqref{eq:pl-size} that
no vertex can be interior to the reflected polygon. Nor can \(P\)
be unbounded. If \(v\) is a unit recession direction, the conditional
law of \(v\cdot X\) at fixed perpendicular coordinate is a translated
exponential on a half-line, of rate \(h\cdot v>0\). A line fiber
would give infinite conditional mass and in a closed convex
support would force lineality. Total variance therefore gives
\(1\ge1/(h\cdot v)^2\), contradicting \(|h|<1\). By the crossing
count \(P\) is a triangle with all three vertices exterior.

\subsection{Exclusion of the stationary triangle}
Let \(p_i>0\), \(1\le i\le3\), be the barycentric coordinates of
the mark zero in this triangle. Reflection of vertex \(i\) has
coordinates \(2p_j-\mathbf1_{j=i}\); hence all \(p_i<1/2\).
Write \(v_1,v_2,v_3\) for the vertices and
\(\eta_i=-h\cdot v_i\) for their logarithmic weights (heights).
For a unit interval tilted by \(e^{st}\) the mean is
\[
 m(s)=\frac{\int_0^1 t e^{st}\,dt}{\int_0^1 e^{st}\,dt}
      =\tfrac12+\tfrac12(\coth u-1/u),\qquad u=s/2,\quad m(0)=1/2 .
\]
On the edge between \(v_j,v_k\) the barycentric coordinate at
\(v_j\) ranges from \(1-2p_k\) to \(2p_j\) in the overlap. The
midpoint identity~\eqref{eq:pl-edge} is therefore
\begin{equation}\label{eq:pl-tri}
          p_j-p_k=m(\eta_j-\eta_k)-1/2 .
\end{equation}
The function \(m(s)-1/2\) is strictly concave on \(s>0\).
Differentiating twice reduces this to
\(\sinh^3u>u^3\cosh u\) for \(u>0\). In the series for the two
sides, the coefficients of \(u^{2j+1}\) multiplied by \((2j+1)!\)
are \((3^{2j+1}-3)/4\) and \((2j+1)(2j)(2j-1)\) for \(j\ge1\).
They agree for \(j=1,2\); thereafter the first increases by a
factor greater than nine and the second by at most \(7/2\).
If all three heights were distinct, the sum of the differences in
\eqref{eq:pl-tri} from largest to middle and middle to smallest
would exceed the direct difference. Thus two heights coincide.

If the heights, up to an additive constant, are \(0,0,s\) with
\(s\ne0\), equation~\eqref{eq:pl-tri} gives \(p_1=p_2\) and
\(p_3=2m(s)/3\). Under the actual tilted area law the third
barycentric coordinate has density proportional to \((1-t)e^{st}\).
Its mean, which must also be \(p_3\), is
\[
 m(s)-\frac{m'(s)}{1-m(s)}>\frac23m(s).
\]
Indeed \(m'(s)\) is the variance for the interval tilt, and
\(m(s)(1-m(s))-3m'(s)>0\) for \(s\ne0\). Substitution and
multiplication by \(2u^2\sinh^2u\) reduce the last sign to that of
\(\tfrac12u\sinh(2u)+u^2+1-\cosh(2u)\). Its power series
vanishes through degree four and has coefficients
\(2^{2j}(j/2-1)/(2j)!>0\) at \(u^{2j}\) for \(j\ge3\).
This rules out two unequal heights. With all heights equal the
law is uniform, \(p_i=1/3\), and the overlap removes three disjoint
corners each of area fraction \(1/9\). Its affinity \(2/3\)
exceeds \(4/e^2\), contrary to~\eqref{eq:pl-compet}. This excludes
the case \(m\ge3\).

When \(m=1\) a bounded polygon would have exactly one exterior
vertex. The remaining consecutive vertices, at least two, are interior
to \(-P\). Their full chain of edges meets a clipped edge at an
interior vertex, contrary to~\eqref{eq:pl-vertex}. An unbounded
polygon has its single exterior vertex at infinity. If it has at
least two finite vertices, a full finite edge meets a clipped
infinite ray at an interior vertex, with the same contradiction.
A full-dimensional pointed polygon has at least one finite vertex:
in the halfplane description its boundary consists of finite edges
and vertices joining its two outer rays, unless it is a halfplane,
strip or the whole plane. Thus \(P\) has one finite vertex and is
a translated wedge. Linear coordinates along its rays turn the
integrable exponential density into a product of two independent
one-sided exponentials. Its affinity is \(4/e^2\).

This proves Proposition~\ref{prop:pl-polygon}. To obtain
the inequality on any closed full-dimensional support with an
integrable tilt, exhaust its interior by increasing bounded
inscribed polygons, using convex hulls of a dense sequence of
interior points. Restrict the same tilted density to each polygon
and normalize. These probabilities and their means converge by
integrability of the original law and its first moment.
Recentering gives convergence in total variation by translation
continuity in \(L^1\). Total variation convergence implies convergence
of affinity since the \(L^2\) distance between square roots of
densities is bounded by the square root of their \(L^1\) distance.
This proves the inequality for all log-affine laws. The mixture lemma
and~\eqref{eq:pl-dual} now prove it for all planar log-concave laws.
To classify equality we must still exclude nonpolygonal supports
whose polygonal approximants approach \(F_0\).

\subsection{A limiting equality support}
Suppose a log-affine law on a closed full-dimensional support \(P_0\)
attains \(4/e^2\). Normalize its mean to zero and its covariance to
\(I\), and denote its rate by \(h_0\). Then \(F(P_0,0)=F_0\).
We shall approximate this pair by \emph{maximizers} among polygons.
The number of sides may grow. A penalty keeps the supports and marks
near the specified pair, so no affine normalization may be made
after adding it. Three crossing pairs will force a triangle, while
one pair will put the limiting boundary on at most three lines.
In either case Proposition~\ref{prop:pl-polygon} will then apply to
the limiting support itself.

Let \(\phi\) be continuous, positive in the interior of \(P_0\),
negative outside \(P_0\), zero on its boundary, and bounded in
absolute value by \(e^{-|x|^2}\). For example, multiply that
Gaussian by signed distance to the boundary truncated to \([-1,1]\),
with the positive sign inside. Set
\begin{equation}\label{eq:pl-pen}
 \Phi(P,w)=\int_{\R^2}\phi(x)
       (\mathbf1_P(x)-\mathbf1_{P_0}(x))\,dx+e^{-|w|^2}-1\le0 .
\end{equation}
If \(\Phi(P_i,w_i)\to0\), the two nonpositive terms separately
tend to zero, so \(w_i\to0\). Each compact subset of
\(\operatorname{int}P_0\) is eventually inside \(\operatorname{int}P_i\).
Indeed, by separating at any omitted point one would omit a half-ball
of fixed radius and positive lower bound for \(\phi\). In particular
there is a common interior ball around zero. Conversely, including a
point of a compact subset outside \(P_0\) costs a fixed positive
amount: its convex hull with the common ball contains a smaller
ball still uniformly outside \(P_0\), obtained by interpolating
a small fixed fraction of the way toward the common ball.
Thus exterior compacts are eventually disjoint. Every finite
boundary point of \(P_0\) is consequently the limit of boundary
points of \(P_i\), by taking segments between arbitrarily close
interior and exterior points.

This convergence also controls integrals on unbounded supports.
If \(x_i\in P_i\), \(|x_i|\to\infty\) and \(x_i/|x_i|\to v\),
interpolation with each point in \(\operatorname{int}P_0\) and
exclusion of exterior compacts give \(y+tv\in P_0\) for all
\(y\in P_0,\ t\ge0\). Hence \(v\) is a recession direction of
\(P_0\). When \(P_0\) is bounded the supports stay uniformly
bounded for small penalties. Otherwise \(h_0\) has strictly
positive minimum on the compact unit recession directions. It
follows that for some \(c,L>0\), uniformly when \(\Phi\) is
sufficiently close to zero, \(h_0\cdot x\ge c|x|\) on
\(P\cap\{|x|\ge L\}\). Failure for arbitrarily small penalties
would give a sequence as above contradicting that positive minimum.
The bound persists for nearby rates. Testing \(h_0\), using the
common ball to bound the minimizing rates, and applying Fatou and
uniqueness give \(h_i\to h_0\). With the uniform tail bound,
dominated convergence gives \(G_{P_i}(w_i)\to G_{P_0}(0)\)
and convergence of the covariances to \(I\). The same bound excludes
unbounded overlap points, since both \(x\) and \(2w_i-x\) would
have large positive \(h_0\)-coordinate. Thus the overlaps converge
in area by convergence off their boundaries.

Choose \(\varepsilon>0\) decreasing to zero. For each
\(\varepsilon\) choose \(N_\varepsilon\) such that the supremum of
\begin{equation}\label{eq:pl-object}
                  F(P,w)+\varepsilon\Phi(P,w)
\end{equation}
over polygons with at most \(N_\varepsilon\) sides and interior
marks is at least \(F_0-\varepsilon^2\). To see this, take \(w=0\)
and inscribe increasing bounded polygons in \(P_0\) as above;
their penalties tend to zero, and the just-proved integral convergence
gives \(F\to F_0\). By the finite polygon inequality \(F\le F_0\),
a sequence sufficiently close to the supremum has
\(\Phi\ge-2\varepsilon\). For small \(\varepsilon\) this gives a
common interior ball, a fixed margin for the mark inside it and a
common tail bound at \(h_0\). With \(N_\varepsilon\) fixed, pass to
limits of normals, offsets and marks. The limiting polygon has an
integrable rate by that tail bound. Its own minimizing rate is
positive on its unit recession directions; the same escaping-direction
argument gives a common exponential majorant for nearby rates on the
approximating polygons. Testing this rate and using the common ball
and Fatou gives convergence of the optimizing rates and both areas.
The signed-area penalty passes by Gaussian domination. Thus
\eqref{eq:pl-object} attains its maximum. For any sequence of such
maximizers \((P_\varepsilon,w_\varepsilon)\), its penalties tend to
zero, giving all the convergences above as \(\varepsilon\to0\).

Translate the mark of each finite maximizer to zero only for the
following calculations. In the translated coordinates write
\(h,Z,D,\Sigma\) for its rate, normalizer, overlap and covariance.
The first variation on a side \(E\) now uses the effective weight
\begin{equation}\label{eq:pl-effective}
 f_\varepsilon(x)=e^{-h\cdot x}
          +\varepsilon Z\phi(x+w_\varepsilon)
       =e^{-h\cdot x}(1+O(\varepsilon)).
\end{equation}
The relative error is uniform in \(x\), by Gaussian decay and
boundedness of \(h,Z,w_\varepsilon\). In particular the weight is
positive for small \(\varepsilon\). The strip calculation for the
penalty requires only continuity of \(\phi\) and its tail bound.
Consequently every side has active overlap, none coincides with a
reflected active side, and~\eqref{eq:pl-edge} holds with the same
\(2Z/D\) and effective side weight \(f_\varepsilon\). The tangent
cone argument and the crossing count are unchanged, since they
use just this activity and the absence of coincidences. At fixed
\(P\), the gradient and Hessian of the added mark penalty are both
\(O(\varepsilon)\). Hence \(\nabla\log D_P=h+O(\varepsilon)\), and
the trace inequality and transverse crossing formula now give
\begin{equation}\label{eq:pl-pertangle}
 4\sum_{\text{crossings}}\cot\theta
 \le \big(\operatorname{tr}\Sigma^{-1}-|h|^2+O(\varepsilon)\big)D
   =\big(2-|h_0|^2+o(1)\big)D .
\end{equation}

We need edge estimates uniform in lengths and side counts. On a
full edge of length \(L\) the effective mean arclength divided by
\(L\) is \(1/2\). By~\eqref{eq:pl-effective} the ordinary exponential
mean in this coordinate differs from it by \(O(\varepsilon)\),
uniformly because the coordinate takes values in \([0,1]\).
If \(s\) is the log-weight change along the side, this mean is
\(m(s)\), strictly increasing with \(m(0)=1/2\). Thus \(s=o(1)\)
uniformly on full edges. Using their effective mass,
\begin{equation}\label{eq:pl-level}
 \sup_{x\in E}\left|-h\cdot x-\log(2Z/D)\right|=o(1)
                         \qquad(E\ \text{full}).
\end{equation}
At a vertex \(v\) interior to the reflected polygon the effective
mean on an incident edge is \(d_E/2\) from \(v\). If the ordinary
exponential is increasing on this edge, its length is finite and
\(1/2<m(s)\le1/2+O(\varepsilon)\), so once again \(s=o(1)\). On
a decreasing or constant edge its maximum is attained at \(v\).
Thus the effective weight on the entire edge is bounded above by
\((1+o(1))e^{-h\cdot v}\) in all cases. The half-line first-moment
bound used in~\eqref{eq:pl-vertex} gives
\begin{equation}\label{eq:pl-pertvertex}
              -h\cdot v\ge\log(2Z/D)-o(1).
\end{equation}
All displayed \(o(1)\) are uniform over the indicated edges.

Pass to a subsequence on which either \(m\ge3\) always or \(m=1\)
always. In the first case~\eqref{eq:pl-angles} and
\eqref{eq:pl-pertangle}, together with \(D\to4G_{P_0}(0)/e^2\)
and~\eqref{eq:pl-size} for the limiting isotropic law, exclude
\(m\ge5\) for small \(\varepsilon\). They also give
\(\sqrt8\,|h_0|<2-\log2\) as in~\eqref{eq:pl-numerical}.
Any vertices interior to the reflected polygons stay in their
bounded overlaps. A limit of such vertices would lie in \(P_0\)
and would contradict \eqref{eq:pl-size} and~\eqref{eq:pl-pertvertex},
since \(\log(2Z/D)\to2-\log2\). Nor can there be unit recession
directions \(v\) along a subsequence: the conditional exponential
argument gives \(v^\top\Sigma v\ge1/(h\cdot v)^2\), whereas
\(\Sigma\to I\) and \(|h|\to |h_0|<1\). Thus eventually \(m=3\)
and all vertices are exterior. The crossing count makes the polygons
triangles, and the finite-normal compactness argument makes their
limit polyhedral. We do not need the perturbed triangles to obey
the exact midpoint equation~\eqref{eq:pl-tri}.

In the second case there are only two crossings. Every clipped side
contains at least one crossing by activity and transversality, so
there are at most two clipped supporting lines. Pass to limits of
their unit normals and offsets in the extended half-line, repeating
a line if necessary. Every finite boundary point of \(P_0\) is a
limit of boundary points of the polygons. If these lie on clipped
lines, a further subsequence puts their limit on one of at most two
limiting lines with finite offset. Otherwise~\eqref{eq:pl-level}
puts it on \(-h_0\cdot x=2-\log2\). If \(h_0=0\), this last
possibility is empty. Thus at most three lines cover the boundary.
A line meeting the interior can contain at most two boundary points,
by convexity. Discard the lines meeting the boundary in finitely
many points. The remaining lines form a closed set containing a
dense subset of the boundary, since the boundary has no isolated
points. They therefore cover it, and each supports the body. Their
inward halfplanes cut out \(P_0\), because a segment from zero to
any exterior point crosses one of these lines and ends strictly on
its exterior side. This also makes \(P_0\) polyhedral. In either
case the finite polygon classification applies to the actual
equality pair: its support is a translated wedge.

\subsection{Equality in the mixture}
Let a full-dimensional centered log-concave law attain the bound.
By Lemma~\ref{lem:pl-mixture} and~\eqref{eq:pl-dual}, almost every
component must attain it as well. Components on proper subspaces
have affinity at least \(2/e>4/e^2\). Each remaining component is
a centered exponential wedge with density
\begin{equation}\label{eq:pl-wedge}
 f(x)=c e^{-(p+q)\cdot x}
       \mathbf1_{\{p\cdot x\ge-1,\ q\cdot x\ge-1\}},
\end{equation}
for linearly independent covectors \(p,q\). Indeed one may use the
linear coordinates in which the two independent coordinates are
unit exponentials minus one. Densities in the mixture can be chosen
jointly measurable, for example by taking limits of normalized
small-ball masses along rational radii at Lebesgue points.

For almost every \(x\) the pointwise Cauchy--Schwarz inequality in
the mixing probability, applied to the two square roots of the
component densities at \(x,-x\), must be equality, since it is so
after integration. Squaring the two-by-two determinant and integrating
over two independently sampled components then shows that for almost
every pair \(f_1,f_2\)
\[
 \sqrt{f_1(x)f_2(-x)}=\sqrt{f_2(x)f_1(-x)}
        \quad\text{for almost every }x.
\]
Each pair is positive on a common neighborhood of zero. There the
identity gives equality of the slopes \(p+q\) of their negative
logarithms. Their open overlap parallelograms
\(\{|p\cdot x|<1,\ |q\cdot x|<1\}\) must coincide as well. If they
differed, an open set of ray directions would have strictly ordered
exit distances. Avoid the finitely many directions of ties between
the absolute values of the two coordinates for either parallelogram.
Immediately past the earlier exit, exactly one of the two values of
that density at opposite points is positive, while both values
of the other density are positive. This persists on an open set
and contradicts the displayed equality. The two pairs of parallel
supporting lines of a common parallelogram recover \(p,q\) up to
signs and order. Since their sum is known and they are linearly
independent, it determines those signs as well. Centering and
normalization now give identical densities. Almost all pairs
of components agree, so the original law is a single exponential
wedge. Conversely affinity multiplies on independent coordinates,
and the scalar exponential has value \(2/e\). This completes the
proof of Theorem~\ref{thm:affinity}.

\section{The scalar integral inequality}\label{sec:scalar}

Let \(g\) be a nonzero integrable log-concave density on the real line, with no mass normalization required. Fix any real \(k>1\), and put
\[
      p=k-1,\qquad t=p/k,\qquad
      H(x)=\inf_{\lambda\in\mathbb R}\log\int g(y)e^{\lambda(y-x)}dy .
\]
Then
\begin{equation}
 {\displaystyle
  A(g):=\int_{\R} e^{pH(x)}\,dx
    \ \le\ \frac{e^p\Gamma(k)}{k^k}\ B(g)^k,\qquad
                        B(g):=\int g^t .}                            \label{sc:eq1}
\end{equation}
Equality holds precisely for the one-sided exponential up to scaling and an invertible affine change of variable. Indeed for \(g(x)=e^{-x}\ind_{\{x>0\}}\) the minimizing tilt on its support is \(1-1/x\), so \(H(x)=1+\log x-x\), \(A=e^p\Gamma(k)/p^k\), \(B=1/t\).

We first show that the negative logarithm of a maximizing density is piecewise affine with finitely many knots (Lemma~\ref{lem:sc-knots}). A joint translation and shear then tests all changes of slope at once. Its second variation (Lemma~\ref{lem:sc-signed}), compared with the variance of the slopes on the affine intervals, rules out every knot. Finally, Proposition~\ref{prop:sc-tilt} compares the exponential densities on single intervals.

\subsection{Existence and regularity}\label{sc:sub2}

We first collect the compactness estimates needed for the variation. Up to boundary points all supports are open intervals, and we work with the continuous positive representative there. The distribution function and the survival function are log-concave. Indeed for a log-concave density \(f\), the integral of \(f(x-z)/f(x)\) over \(z\ge0\) is nondecreasing in \(x\) in the support by concavity of \(\log f\). The logarithmic derivative of the distribution function is its reciprocal. Reflect to obtain the other tail. Every integrable such density has exponential decay on each unbounded side, by taking a decreasing secant of the logarithm there, and has a finite supremum.

For a centered variance-one log-concave law, all fixed absolute moments are bounded by fixed constants. Chebyshev at \(\pm2\) and the two log-concave tails just proved give the exponential tail uniformly. Interpolation gives a fixed lower bound on the first absolute moment. Centering, then Cauchy--Schwarz, give a fixed positive exterior probability beyond a fixed positive threshold on each side of zero. Discard the complement of a sufficiently large fixed interval and then its points of very low density. What remains has a point on each side beyond those thresholds. By log-concavity the density is bounded below by a fixed \(a>0\) on an interval about zero. Interpolating halfway between that interval and any point gives an upper density cap by integration. The same halfway interval argument using the second moment gives density less than \(a/2\) at all sufficiently distant points. Concavity along rays therefore gives
\[
                 f(y)\le C e^{-c|y|}.
\]
In particular a nondegenerate log-concave variable of standard deviation \(\sigma\) has density cap \(C/\sigma\) and second moment bounded by a constant times the square of its first absolute moment. For the latter fact use the fourth moment bound and interpolation, allowing an arbitrary mean.

The ratio in \eqref{sc:eq1} is invariant under multiplication by a positive constant and invertible affine changes, by substitution. Thus for compactness take \(g\) centered, variance one, of total mass one. Then \(B\) is bounded below and \(H(x)\le C-c'|x|\) uniformly by testing two fixed small opposite tilts. Thus the supremum is finite.

Along a maximizing sequence \(g_j\) take a subsequence with convergent values at every rational. Let \(I\) be the open interval spanned by the rational points with positive limits. It contains the fixed interval about zero. On each compact subinterval of \(I\) the log densities are eventually bounded on a slightly larger interval, by the cap and the limits at two surrounding rationals. Concavity then gives equicontinuity and local uniform convergence. Outside the closure of \(I\) the densities converge to zero by interpolation with the fixed interior interval, since a positive subsequential lower bound outside would give one at a rational point still outside. The limit \(g\), up to boundary null sets, has the same normalization and convergence of \(B\) by the exponential bound.

For any \(\lambda\) with \(e^{\lambda y}g\) integrable, the corresponding tilted integrals converge as well. In either direction there is a sufficiently distant fixed point of convergence where the limiting tilted density is less than \(a/4\). Since the values at zero are at least \(a\), log-concavity gives a common eventual integrable tail bound for that tilt. Taking the infimum yields \(\limsup H_{g_j}(x)\le H_g(x)\). By the common integrable majorant of \(e^{pH_{g_j}}\), the numerator is upper semicontinuous, proving existence.

Fix any maximizer \(g\), write its open support \(I=(l,r)\) with endpoints possibly infinite and put \(V=-\log g\) there. At \(x\in I\) the minimum defining \(H\) is achieved at a unique tilt \(\lambda(x)\). Indeed a positive-density interval about \(x\) gives coercivity, Fatou gives lower semicontinuity, and strict convexity on the domain gives uniqueness. Each finite tilt is interior to the Laplace domain by exponential decay of the tilted law. Differentiation shows that
\[
          P_x(dy)=g(y)e^{\lambda(x)(y-x)-H(x)}dy
\]
has mean \(x\), variance \(A_x>0\), and
\[
               H'(x)=-\lambda(x),\qquad \lambda'(x)=1/A_x .
\]
This follows by implicit differentiation in the mean. At a finite endpoint \(H\to-\infty\) by testing arbitrarily large fixed tilts toward that endpoint and dominated convergence.

Outside the support \(e^H\) vanishes. We use also the trial bound \(H(x)\ge h(Q)+\E_Q\log g\) for any density \(Q\) of mean \(x\) with finite terms, by Jensen's inequality for the defining integral. The law \(P_x\) attains equality. Here \(h\) is differential entropy. The terms at \(P_x\) are finite by log-concavity and exponential tails.

\subsection{Variations and contact}\label{sc:sub3}

Let \(\nu\) be the probability law with density \(f_\nu\) proportional to
\(g^t\), and let \(\rho\) have density \(f_\rho\) proportional to
\(e^{pH}\). Mixing the mean-\(x\) laws \(P_x\) against \(\rho\) gives
a third law \(\omega\). If \(p_x\) denotes the density of \(P_x\), then
\[
        f_\nu(y)=g(y)^t/B,\qquad f_\rho(x)=e^{pH(x)}/A,\qquad
        f_\omega(y)=\int p_x(y)\,d\rho(x).
\]
For any measurable scalar \(\psi\) of at most linear growth write
\[
      m_\psi(x)=\E_{P_x}[\psi(Y)],\qquad
      T_\psi(x)=\operatorname{Var}_{P_x}\psi-
                  \frac{\operatorname{Cov}_{P_x}(\psi,Y)^2}{A_x}.
\]
Thus \(T_\psi\) is the squared error of the best affine approximation in that tilt.

For \(g_s=g e^{s\psi}\) log-concave on one or both sides of \(s=0\), with support fixed, the first and second derivatives of \(H_{g_s}(x)\) at zero are \(m_\psi(x),T_\psi(x)\). Indeed differentiating the minimizing mean equation gives tilt derivative \(-\operatorname{Cov}_{P_x}(\psi,Y)/A_x\), yielding these expressions by substitution. Differentiation at fixed \(x\) is valid by exponential moments in a neighborhood of its finite tilt. The same identities hold at all small admissible parameters.

These derivatives pass under the pressure integral. Uniformly at small \(s\), \(H_{g_s}\le C-c|x|\), and the corresponding optimizing laws satisfy \(\E_{P_{x,s}}|Y|\le C(1+|H_{g_s}(x)|)\) by the trial bound for \(g_s e^{\beta|y|}\) at tilt zero for sufficiently small \(\beta>0\). The second moment bound of Section~\ref{sc:sub2} gives an integrable dominating function for both derivatives of \(e^{pH_{g_s}}\), since they are bounded by \(C(1+|H_{g_s}|^2)e^{pH_{g_s}}\).

Thus \(\omega\) has finite second moment and
\begin{equation}
 \begin{split}
   p^{-1}\frac{d}{ds}\log(A/B^k)\big|_0 &=\E_\omega\psi-\E_\nu\psi,\\
   p^{-1}\frac{d^2}{ds^2}\log(A/B^k)\big|_0
        &= \E_\rho T_\psi +p\operatorname{Var}_\rho m_\psi
                                                 -t\operatorname{Var}_\nu\psi .
 \end{split}                                                        \label{sc:eq2}
\end{equation}
In particular \(\E_\omega Y=\E_\nu Y\). The laws satisfy \(\E_\omega f\ge \E_\nu f\) for every convex test \(f\) of at most linear growth, by the admissible direction \(\psi=-f\). They have continuous densities on \(I\). For \(\omega\), to see continuity on any compact subinterval, compare the numerator of \(p_x(y)\) with its normalizing integral on an interval of fixed length separated from \(y\) by a fixed distance in the direction of the tilt. This gives a uniform bound \(C e^{-c|\lambda(x)|}\) there, valid also for arbitrarily large tilts.

The nonnegative call gap
\[
                     D(a)=\E_\omega(Y-a)_+-\E_\nu(Y-a)_+
\]
has \(D''=f_\omega-f_\nu\) on \(I\). Let \(\gamma=V''\) there in the distributional sense, a locally finite nonnegative measure. For any bounded compactly supported function \(b\) on \(I\), the test
\(\psi(y)=\int(y-a)_+ b(a)\,d\gamma(a)\) is admissible in both signs, since the perturbed potential has second derivative \((1-s b)\gamma\). By \eqref{sc:eq2} and continuity \(D=0\) on \(\operatorname{supp}\gamma\). Thus at every such point \(D'=0,\ D''\ge0\). Indeed, with \(\Delta=\omega-\nu\), the tail mass and first moment are
\[
 \Delta((a,\infty))=-D'(a),\qquad
 \int_{(a,\infty)}y\,d\Delta(y)=D(a)-aD'(a).
\]
Both vanish at a contact. Subtracting at successive contacts gives equal masses and first moments on each intervening interval. The total mass and mean identities include the end intervals.

There are at most finitely many points of \(\operatorname{supp}\gamma\) in any interior compact set. To prove this, fix a point of the curvature support. At any support point \(a\), \(f_\omega(a)\ge f_\nu(a)>t f_\nu(a)\). There is an interior compact interval \(K\) such that
\[
              \int_K p_x(y)\,d\rho(x)\ge(t+c) f_\nu(y)
\]
for \(y\) on a small interval \(J\) about \(a\), by increasing \(K\) and continuity. For bounded tests supported on \(J\),
\[
       \E_\rho T_\psi
         \ge (t+c)\int\psi^2\,d\nu-C_K\left(\int_J|\psi(y)|dy\right)^2.
\]
Indeed discard \(x\notin K\) in the nonnegative residual, then bound the two projected coefficients using the bounded density and uniformly positive variance on \(K\). By Cauchy and the lower bound on \(f_\nu\), shrinking \(J\) makes this greater than \(t \E_\nu\psi^2\) for each nonzero test. Thus no such test is admissible in both signs by \eqref{sc:eq2}. If \(J\) had three distinct points of \(\operatorname{supp}\gamma\), take three disjoint compact neighborhoods there with positive measure and a nontrivial combination \(b\) of their indicators satisfying \(\int b\,d\gamma=\int a b\,d\gamma=0\). The preceding integral test would be nonzero and supported on \(J\), a contradiction. This proves local finiteness of the knot set.

\subsection{Excluding knots near either endpoint}\label{sc:sub4}

\begin{lemma}[Finitely many knots]\label{lem:sc-knots}
For every maximizer \(g\) of \(A(g)/B(g)^k\), the convex potential
\(V=-\log g\) is piecewise affine on the interior of its support,
with only finitely many knots. The measures \(\omega\) and \(\nu\)
have the same mass and first moment on each affine interval between
successive knots or support endpoints.
\end{lemma}
\begin{proof}
Section~\ref{sc:sub3} proves local finiteness of the support of
\(V''\) and the mass and first-moment identities at its contacts.
It remains to exclude accumulation at either endpoint. If knots
approach the left endpoint, take a sequence of them denoted by \(a\) and put
\[
     F(z)=\nu((-\infty,z)),\quad F=F(a)\to0,\quad
        \psi(y)=(a-y)_+,\quad w=\E_\nu\psi/F>0 .
\]
Since \(a\) is a positive atom of \(V''\), \(\psi\) is admissible in both signs. Then
\begin{equation}
       \E_\omega\psi=Fw,\qquad \E_\rho T_\psi\le t \E_\nu\psi^2.       \label{sc:eq3}
\end{equation}
We will obtain a lower bound on \(\E_\rho T_\psi\) arbitrarily close
to \(\E_\nu\psi^2\), contradicting \(t<1\). For a tilt of mean \(x\),
write \(q(x)=P_x(Y<a)\). We first bound the \(\rho\)-mass of tilts
with \(q\ge\delta\) by separating means near the left tail from
means farther to its right. The tilts with \(q\) near one and those
with intermediate \(q\) each contribute \(o(Fw)\) to the hinge's
first moment. On the remaining tilts \(q<\delta\), the affine
projection removes only a small fraction of the squared hinge.

By log-concavity of the distribution function, with \(h=F'(a)/F\),
\[
           w=\int_0^\infty F(a-z)/F\,dz\le h^{-1},\qquad
                                  F(a+Cw)\le e^C F.
\]

The conditional tail of \(\psi\) given \(\psi>0\) is log-concave, equals one at zero and is at most \(1/2\) at \(2w\). Hence
\begin{equation}
 Fw^2\le \E_\nu\psi^2\le C_0Fw^2,\qquad
       \E_\nu[\psi^2 \ind_{\{\psi>Lw\}}]\le C_0e^{-cL}Fw^2.             \label{sc:eq4}
\end{equation}

The ratio \(f_\rho/f_\nu\) tends to zero at both endpoints, finite or infinite. Indeed \(H(x)+V(x)\le h(P_x)\) by Jensen. The first moment estimate in Section~\ref{sc:sub3}, followed by comparison with a two-sided exponential of suitable scale, gives \(h(P_x)\le C+\log(1+|H(x)|)\). Thus
\[
    \log(f_\rho(x)/f_\nu(x))
                 \le (p-t)H(x)+C+t\log(1+|H(x)|)\to-\infty
\]
since \(p>t\). As \(F(a+Cw)\to0\), we have \(\rho((-\infty,a+Cw))=o(F)\) for every fixed \(C\), and \(\sup_{x<a}f_\rho(x)/f_\nu(x)=o(1)\) on the common support.

For fixed small \(\delta>0\), we claim that \(\rho\{q\ge\delta\}=o(F)\). Write \(\sigma_x=\sqrt{A_x}\). The tilted density is at most \(C/\sigma_x\). Placing mass \(q\) at this height immediately to the left of \(a\) minimizes its first moment about \(a\), so \(\E_{P_x}\psi\ge q^2\sigma_x/(2C)\). If \(q\ge\delta\) and \(x\ge a+Mw\), Chebyshev's inequality gives \(\sigma_x\ge\sqrt{\delta}\,Mw\). Integrating and applying \eqref{sc:eq3} yields
\[
 \rho\{q\ge\delta,\ x\ge a+Mw\}\le \frac{2CF}{M\delta^{5/2}}.
\]
For fixed \(M\), the part \(x<a+Mw\) costs \(o(F)\) by the preceding tail estimate. Divide by \(F\), take the upper limit and then let \(M\to\infty\).

Choose a fixed \(\delta_0>0\) small enough that \(q>1-\delta_0\) implies \(a-x\ge c\sigma_x\) by the two-sided exterior probability in Section~\ref{sc:sub2}. Then \(\E_{P_x}\psi\le C(a-x)\) there, and its integral against \(\rho\) is \(o(Fw)\) by the ratio bound.

On \(\delta\le q\le1-\delta_0\), \(T_\psi(x)\ge c_\delta \E_{P_x}\psi^2\). Indeed standardize each tilt and divide the hinge by \(\sigma_x\). Its threshold stays in a fixed compact interval by Chebyshev. A failure would give, by the scalar compactness in Section~\ref{sc:sub2}, a limiting standardized law on which a hinge crossing its interior is affine in \(L^2\), an impossibility. The required hinge moments and mixed moments converge by the uniform exponential bound. By \eqref{sc:eq3}, \eqref{sc:eq4} and Cauchy, the first moment integrated over this part is at most \((o(F)c_\delta^{-1} t \E_\nu\psi^2)^{1/2}=o(Fw)\). Together,
\[
                     \int_{q\ge\delta} \E_{P_x}\psi\,d\rho=o(Fw).
\]

On \(q<\delta\), the squared norm of the affine projection of \(\psi\) under \(P_x\) is at most \(C\sqrt\delta \E_{P_x}\psi^2\) by Cauchy, since any affine function normalized in \(L^2(P_x)\) has bounded fourth moment. Thus \(T_\psi\ge(1-C\sqrt\delta)\E_{P_x}\psi^2\) there. Take the convex function equal to \(\psi^2\) until \(\psi=Lw\) and extended linearly thereafter. It is at most \(2Lw\psi\). The convex test comparison of Section~\ref{sc:sub3} and \eqref{sc:eq4} therefore give, for every fixed \(L\),
\[
     \int_{q<\delta} \E_{P_x}\psi^2\,d\rho
          \ge \E_\nu\psi^2-C_0e^{-cL}Fw^2-o(Fw^2).
\]
Now \eqref{sc:eq3} gives \(t\ge(1-C\sqrt\delta)(1-C_0e^{-cL})\) in the limit. Take \(L\to\infty\), then \(\delta\to0\), contradicting \(t<1\). Reflection treats the other endpoint. Thus \(V''\) is supported on a finite set and \(V\) is affine between its atoms.
\end{proof}

\subsection{A signed variation of all knots}\label{sc:sub5}

Write \(b=V'\), piecewise constant. Let \(a_i\) be the knots in increasing order and \(\Delta_i>0\) the jumps of \(b\) there. Extend \(V\) affinely across any finite endpoint using its last slope, obtaining a globally Lipschitz convex function on the line. We continue to use \(g=e^{-V}\ind_I\) for the actual density, regardless of this extension. Equal masses and first moments on the affine intervals imply
\begin{equation}
              \E_\omega b^2=\E_\nu b^2,\qquad
                 \E_\omega[b\ell]=\E_\nu[b\ell]
                                \quad(\ell\text{ affine}).           \label{sc:eq5}
\end{equation}

\begin{lemma}[Signed variation at a maximizer]\label{lem:sc-signed}
Let \(g\) maximize \(A(g)/B(g)^k\), and let \(\Delta_i\) be the
jump of the slope \(b=V'\) at the knot \(a_i\). Then
\begin{equation}\label{sc:eq10}
      \frac1k\operatorname{Var}_\nu b
      \ \le\ \sum_i\Delta_i\bigl(f_\omega(a_i)-f_\nu(a_i)\bigr).
\end{equation}
\end{lemma}

We prove the lemma by moving the knots and support together. The
following identity expresses the change in the fitted mean in terms
of densities at the knots.

\subsubsection{A mixed tilt identity}

One has
\begin{equation}
           \E_\rho[\lambda(x) \E_{P_x} b]
                           =\sum_i\Delta_i(f_\nu(a_i)/t-f_\omega(a_i)). \label{sc:eq6}
\end{equation}
Here \(f_\rho'=-p\lambda f_\rho\) and \(\int (1+|x|)|f_\rho'|\,dx<\infty\), by unimodality of \(f_\rho\), its endpoint limits zero and its exponential tails. Define \(L(y)=\int\lambda(x)p_x(y)\,d\rho(x)\). Differentiating the tilted densities on each affine interval yields
\[
                     L=f_\omega'+b f_\omega .
\]
The function \(L\) is absolutely integrable, by \(\int|\lambda|\,d\rho<\infty\). The identity holds in distributions on \(I\), with no jumps of \(f_\omega\) by continuity. Thus \(f_\omega\) has finite endpoint limits. Also \(\int L=0\) by integrating \(f_\rho'\).

The first moment identity holds for finite and infinite endpoints:
\[
 \int_I yL(y)\,dy=\int_I x\lambda(x)\,d\rho(x)
     =-p^{-1}\int_I x f_\rho'(x)\,dx=1/p .
\]
For Fubini, Section~\ref{sc:sub3} bounds \(\E_{P_x}|Y|\) by
\(C(1+|H(x)|)\). Its product with \(|\lambda(x)|\) is
\(\rho\)-integrable by substituting \(u=H(x)\) on the two
monotone branches, since \(H'=-\lambda\) and \(f_\rho=e^{pH}/A\).
The boundary term \(x f_\rho(x)\) vanishes at finite endpoints
by the endpoint limit and at infinite endpoints by exponential decay.

For the next integration by parts, choose an affine \(\ell\) matching
the two terminal slopes of \(b\) when both endpoints are finite. With
one finite endpoint take its slope as a constant \(\ell\), and with
none take \(\ell=0\). In each case \(\int \ell L=\ell'/p\).

Both \(f_\omega\) and \(f_\nu\) vanish at infinite endpoints by integrability and existence of limits. Hence \(b-\ell\) has no boundary term with either density. Integration by parts, \eqref{sc:eq5}, then \(f_\nu'=-tb f_\nu\) give
\[
 \begin{split}
 \int bL
  &=\ell'/p-\sum_i\Delta_i f_\omega(a_i)+\ell'
                                   +\int (b-\ell)b\,d\omega\\
  &=\ell'/p-\sum_i\Delta_i f_\omega(a_i)+\ell'
                         +t^{-1}\left(\sum_i\Delta_i f_\nu(a_i)-\ell'\right).
 \end{split}
\]
This is \eqref{sc:eq6}, since \(1/t=1+1/p\).

\subsubsection{Moving the support and fitting the mean}

For small signed \(\epsilon\) put
\[
   T_\epsilon(y)=y+\epsilon V(y+\epsilon),\qquad
   g_\epsilon(T_\epsilon(y))=\exp(-V(y+\epsilon))\quad (y\in I)
\]
and zero off the image. This is an increasing piecewise affine change of variables with slopes \(1+\epsilon b(y+\epsilon)\) positive. The potential of \(g_\epsilon\) is convex since its transformed slopes \(b/(1+\epsilon b)\) increase with \(b\). All these densities are integrable. The horizontal shift inside \(V\) makes the first-order change of the potential cancel the first-order Jacobian term wherever the segment from \(y\) to \(y+\epsilon\) crosses no knot. Each crossed knot contributes a term of order \(\epsilon^2\) after integration.

The denominator changes by
\[
 B(g_\epsilon)=\int_I e^{-tV(y+\epsilon)}
                           (1+\epsilon b(y+\epsilon))\,dy .
\]
If \(h=e^{-tV}\) on the extended interval, this is \(\int_{l+\epsilon}^{r+\epsilon} h-\epsilon[h]_{l+\epsilon}^{r+\epsilon}/t\). Infinite endpoint terms vanish. Differentiation at the endpoints, where the extension is affine in the potential, gives
\begin{equation}
 \begin{split}
     \dot B/B&=(1-t)\E_\nu b,\\
     \ddot B/B&=(2-t)[b f_\nu]_{l}^{r}
                =(2-t)\left(\sum_i\Delta_i f_\nu(a_i)-t \E_\nu b^2\right).
 \end{split}                                                        \label{sc:eq7}
\end{equation}
The bracket is right endpoint minus left endpoint, using inner limits.

For the numerator use the admissible density of \(T_\epsilon(Y)\) when \(Y\sim P_x\). Its mean equals \(x+\epsilon m_\epsilon(x)\), where \(m_\epsilon(x)=\E_{P_x}[V(Y+\epsilon)]\). The exact derivative satisfies
\[
            m_\epsilon'(x)=\frac{\operatorname{Cov}_{P_x}(Y,V(Y+\epsilon))}{A_x},
              \qquad |m_\epsilon'(x)|\le \operatorname{Lip}(V)
\]
by the covariance formula with two independent copies. In particular the mean map is strictly increasing. Its Jacobian is \(1+\epsilon m_\epsilon'(x)\). By the trial bound in Section~\ref{sc:sub2}, at this mean the new \(H\) is at least \(H(x)+\E_{P_x}[d_\epsilon(Y)]\), where
\[
       d_\epsilon(y)=V(y)-V(y+\epsilon)
                                +\log(1+\epsilon b(y+\epsilon)).
\]
Integrate over the mean image, using \(e^z\ge1+z\), to obtain
\begin{equation}
   A(g_\epsilon)/A(g)\ge
           \int (1+\epsilon m_\epsilon')
                   (1+p \E_{P_x}d_\epsilon)\,d\rho(x).               \label{sc:eq8}
\end{equation}
This lower bound avoids differentiation at a moving endpoint for \(p\le1\).

The first-order part \(V(y)-V(y+\epsilon)+\epsilon b(y+\epsilon)\) is a sum of nonnegative triangles, one for each crossed knot. Each has base length \(|\epsilon|\) and height \(|\epsilon|\Delta_i\), vanishing at the original knot and attaining its maximum at the opposite end in the limiting sense. Since \(f_\omega\) is continuous at each knot and \(b\) bounded, Taylor expansion of the logarithm yields
\begin{equation}
 \E_\omega d_\epsilon=\tfrac12\epsilon^2
      \left(\sum_i\Delta_i f_\omega(a_i)-\E_\nu b^2\right)+o(\epsilon^2),
                    \qquad \E_\omega |d_\epsilon|=O(\epsilon^2).     \label{sc:eq9}
\end{equation}

Integration by parts gives
\[
       \E_\rho m_\epsilon'=p \E_\rho[\lambda m_\epsilon]
           =\E_\rho m_0'+\epsilon p \E_\rho[\lambda \E_{P_x} b]+o(\epsilon).
\]
Indeed \(m_\epsilon(x)\) has at most linear growth, uniformly by its bounded derivative and value at a fixed point. The expansion follows from dominated convergence, since the difference quotients are bounded by \(\operatorname{Lip}(V)\). Combining \eqref{sc:eq8}--\eqref{sc:eq9}, the coefficient of \(\epsilon^2/2\) in the lower bound is
\[
          p\left(2\E_\rho[\lambda \E_{P_x}b]
                         +\sum_i\Delta_i f_\omega(a_i)-\E_\nu b^2\right).
\]
At a maximizer the lower bound in \eqref{sc:eq8} is bounded above by \((B(g_\epsilon)/B(g))^k\) for both signs. The first derivatives must agree, and the second-order bound cannot exceed \(k\ddot B/B+kp(\dot B/B)^2\). Substituting \eqref{sc:eq6}--\eqref{sc:eq7} and dividing by \(p\) gives~\eqref{sc:eq10}.
For the simplification, the combined knot coefficient on the lower side divided by \(p\) is \(2f_\nu(a_i)/t-f_\omega(a_i)\), versus \((2-t)f_\nu(a_i)/t\) on the upper side. The mean-square term on the upper side is \(k(1-t)^2(\E_\nu b)^2=(\E_\nu b)^2/k\). 

\subsection{The knot cost is strictly smaller than the variance}\label{sc:sub6}

Set \(h=f_\omega/f_\nu\). On each affine interval of \(V\),
\[
       h(y)=B\,e^{-(1-t)V(y)}
                  \int e^{\lambda(x)(y-x)-H(x)}\,d\rho(x).
\]
The log of the integral is strictly convex in \(y\) by strict H\"older, since \(\lambda(x)\) is strictly increasing.

The integral is smooth in the interior by finiteness on a neighborhood of every interior point. At a knot \(a_i\) the two one-sided log derivatives therefore have downward jump \(\Delta_i/k\). Moreover \(h(a_i)\ge1\) by \(D''(a_i)\ge0\). On each adjacent interval the \(\nu\)-average of \(h\) is exactly one by Lemma~\ref{lem:sc-knots}. Hence the left log derivative \(q_-\) is positive and the right log derivative \(q_+\) negative. For example if \(q_+\ge0\) the function is strictly increasing on the right from a value at least one, contradicting the average.

Write \(a=a_i\). On the left interval use coordinate \(z=a-y\), length \(L\) and density \(f_\nu(a)e^{-\beta z}\). The rate may have either sign when \(L<\infty\). With \(J_L(\beta)=\int_0^L e^{-\beta z}dz\), the mass of that interval is \(p_-=f_\nu(a)J_L(\beta)\). The strict logarithmic supporting bound \(h(a-z)>h(a)e^{-q_-z}\) and mass matching give
\[
                  h(a)< J_L(\beta)/J_L(\beta+q_-).
\]
For every finite-integral rate,
\[
  (1/J_L)'(\beta)=\frac{\int_0^L z e^{-\beta z}\,dz}{J_L(\beta)^2}
                                                       \le1 .
\]
Indeed the numerator integrates \(e^{-\beta(s+t)}\) over the triangle \(s,t>0,\ s+t<L\), contained in the square of side \(L\). It follows that
\[
                f_\omega(a)-f_\nu(a)<q_-p_- .
\]
Applying the same argument to the right interval gives \(f_\omega(a)-f_\nu(a)<-q_+p_+\). Divide by the respective masses and add, using \(q_- - q_+=\Delta_i/k\), to obtain
\[
       f_\omega(a_i)-f_\nu(a_i)
       <\frac{\Delta_i}{k}\frac{p_-p_+}{p_-+p_+}
       \le\frac{\Delta_i}{k}F_i(1-F_i),\qquad
                             F_i=\nu(Y<a_i).
\]

The last inequality holds by monotonicity of \(ab/(a+b)\) in each positive argument, since the two half-lines have masses \(F_i,1-F_i\). On the other hand \(b\) is a constant plus \(\sum_i\Delta_i\ind_{\{Y>a_i\}}\), and all the indicator covariances are nonnegative by nesting. Thus
\[
                   \operatorname{Var}_\nu b\ge
                             \sum_i\Delta_i^2 F_i(1-F_i).
\]
If there is any knot, the preceding strict inequalities contradict Lemma~\ref{lem:sc-signed}. This proves that the density of a maximizer is log-affine on a single interval.

\subsection{The log-affine interval}\label{sc:sub7}

A whole-line log-affine density cannot be integrable, and each half-line case is the scaled exponential. On a bounded interval normalize the length to one and multiply the density by a positive constant so that \(\nu=\Pi_h\), where
\[
 Z(v)=\int_0^1 e^{-v x}dx,\quad \pi_v(x)=e^{-vx}/Z(v),\quad
 \Pi_v(dx)=\pi_v(x)\,dx,\qquad g=\pi_h^{1/t}.
\]
By reflection take \(h\ge0\). Put \(G(x)=\inf_v e^{v x}Z(v)\) and
\[
                   I_h(x)=hx+\log Z(h)-\log G(x).
\]
Then \(B(g)=1\) and \(A(g)=\E_{\Pi_h}e^{-p I_h(X)}\), by pulling the affine tilt through the minimum.

\begin{proposition}[Comparison of interval tilts]\label{prop:sc-tilt}
Let \(\Pi_h\) have density proportional to \(e^{-hx}\) on \([0,1]\),
and let \(I_h\) be its Cram\'er transform.
For every \(s>0\), the probability \(\Pi_h\{I_h(X)\le s\}\) is strictly
increasing in \(h\in[0,\infty)\). As \(h\to\infty\), it tends to
\(\Prb\{E-1-\log E\le s\}\), where \(E\) has the unit exponential law.
\end{proposition}
\begin{proof}

Write \(\mu_v,u_v,T_v\) for the mean, variance and third central moment under \(\Pi_v\). Then \(\mu'_v=-u_v,\ u'_v=-T_v\), and
\[
       \mu_v=\frac1v-\frac1{e^v-1},\quad
       u_v=\frac1{v^2}-\frac1{4\sinh^2(v/2)},\quad
                       T_v>v u_v^2\quad(v>0).
\]
For the strict inequality put \(z=v/2\). Multiplication of the difference by \(v^3\sinh^4 z\) gives
\[
       \sinh^4 z+2z^2\sinh^2 z-2z^3\sinh z\cosh z-z^4 .
\]
The coefficients through degree four vanish and the coefficient at \(z^{2n}\), \(n\ge3\), is
\[
             \frac{2^{2n-3}}{(2n)!}
                     [4^n-4-(2n-4)(2n)(2n-1)].
\]
It vanishes for \(n=3\) and is positive from \(n=4\) onward, since the cubic product then grows by a factor less than four.

For \(h>0\) put
\[
           J_h(v)=\frac{\E_{\Pi_v} e^{hX}-e^{h\mu_v}}{G(\mu_v)} .
\]
Since \(x=\mu_v\) exactly when \(v\) minimizes in \(G(x)\), the logarithmic derivative of the denominator is \(-v u_v\). The numerator \(L(v)\) is \(\E_{\Pi_v}[(X-\mu_v)^2 Q(X)]\) with
\[
     Q(x)=\int_0^1(1-s)h^2e^{h(\mu_v+s(x-\mu_v))}ds
\]
positive increasing in \(x\). Direct differentiation gives
\[
 L'(v)=-\E_{\Pi_v}[(X-\mu_v)^3 Q(X)]\le -(T_v/u_v)L(v).
\]
The inequality follows from nonnegative covariance of \(X-\mu_v\) and \(Q(X)\) under the weighting \((X-\mu_v)^2\). Thus \(J_h\) decreases strictly for \(v>0\).

Also \(J_h(-v)\ge J_h(v)\) for \(v\ge0\). By reflection and symmetry of \(G\), this amounts to \(\E[\sinh(hY)]\ge \sinh(h\,\E Y)\) for \(Y=1/2-X,\ X\sim \Pi_v\). Conditional on \(|Y|=z\) the two relevant expectations are \(\E[Y\mid z]=z\tanh(vz)\) and \(\E[\sinh(hY)\mid z]=\tanh(vz)\sinh(hz)\). Apply convexity of \(\sinh\) on the positive half-line twice.

For fixed \(s>0\) the strictly convex \(I_h\) has its minimum zero at \(\mu_h\) and diverges at both endpoints. Let \(\alpha=\mu_{v_\alpha}<\mu_h<\beta=\mu_{v_\beta}\) be the two roots of \(I_h(x)=s\). At either root \(x=\mu_v\) one has \(x'=-(\mu_h-\mu_v)/(v-h)\) as \(h\) varies. An antiderivative of \((\mu_h-x)\pi_h(x)\) is \(\pi_h(x)K_h(x)\), where
\[
            K_h(x)=x/h-(e^{h x}-1)/(h(e^h-1)).
\]
Inserting the exact mean formula gives
\[
    h(e^h-1)\left(K_h(x)-\frac{\mu_h-\mu_v}{v-h}\right)
                                     = Z(v-h)/Z(v)-e^{hx}.
\]
Since \(\pi_h(x)=e^{-s}/G(x)\) at the roots, differentiating the distribution function gives
\[
      \frac d{dh}\Pi_h\{I_h\le s\}=
        \frac{e^{-s}}{h(e^h-1)}[J_h(v_\beta)-J_h(v_\alpha)]>0.
\]
Indeed \(I_h(1-\alpha)=s+h(1-2\alpha)>s\) gives \(\beta<1-\alpha\), hence \(|v_\beta|<v_\alpha\). At \(h=0\) use continuity.

Finally \(hX\) under \(\Pi_h\) converges to \(E\) as \(h\to\infty\), and \(G(x)\sim e x\) as \(x\downarrow0\) by the explicit mean parametrization. Thus \(I_h(y/h)\to y-1-\log y\) locally uniformly for \(y>0\). The limiting cost has no atoms, which gives the asserted convergence of distribution functions.
\end{proof}

Integrating the strict distribution-function comparison against
\(p e^{-ps}\,ds\) shows that every finite interval gives strictly
less than the Laplace transform of \(E-1-\log E\) at \(p\), namely
\(e^p\Gamma(k)/k^k\). A maximizer exists, and the one-sided
exponentials attain this value. This proves~\eqref{sc:eq1} and its
equality statement.

\section{The next dimension}
The product of three one-sided exponentials has affinity \(8/e^3\) at its mean. Does every full-dimensional log-concave probability density on \(\R^3\) satisfy this lower bound? It holds for the product of any planar and scalar log-concave laws: the affinities multiply, and the factors are at least \(4/e^2\) and \(2/e\). The compact-window argument of Lemma~\ref{lem:pl-mixture} uses affine tests in the ambient dimension and applies also in dimension three. It reduces the remaining inequality to full-dimensional log-affine laws, since lower-dimensional components satisfy the planar or scalar bound. Even an exponential tilt on a tetrahedron poses a sharp test. On \(T_R=\{x_i\ge0:\sum_{i=1}^3 x_i\le R\}\) take the density \(e^{-\sum_i x_i}/Z_R\) with mean \(a_R(1,1,1)\). Dominated convergence gives \(Z_R\to1\) and \(a_R\to1\). Once \(R>6a_R\), the intersection with the reflection is \([0,2a_R]^3\), so the affinity is \((2a_R)^3e^{-3a_R}/Z_R\to8/e^3\). Can a tilt on any tetrahedron have smaller affinity? In the plane, varying an edge determines the location of its clipped segment and a second variation counts crossings on the overlap boundary. A facet in space can have a clipped polygon with several sides even after its area and centroid have been fixed. The bound \(8/e^3\) for every spatial log-concave density would give the three-dimensional order-two Cram\'er inequality by the midpoint identity.

\section*{AI statement}
GPT-6, Claude Opus~5.5, Gemini Carbon and Gemini Neon assisted with the proofs, exposition and review.
The author takes full responsibility for all mathematical results and the contents of this manuscript.

\end{document}